\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\diam}{\operatorname{diam}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Stress Localization and the Cubic Self-Coupling of Tensor Waves},pdfsubject={Conserved stress, transverse traceless waves and cubic interactions},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Stress Localization and the Cubic\\[.14em] Self-Coupling of Tensor Waves}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\divv}{\operatorname{div}}

\newcommand{\cF}{\mathcal F}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\wh}{\widehat}

\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How tightly must the stress of a tensor wave be localized for its measured energy to determine its cubic self-coupling? We fix the free energy density of a transverse traceless wave in three spatial dimensions. At small spatial momentum transfer we require the projected quadratic force to agree with a prescribed multiple of the projected stress in a conserved tensor carrying this energy. Among constant-coefficient cubic actions with at most two derivatives this selects the cubic interaction of Einstein gravity in the exponential spatial metric coordinate. The coefficients may initially break rotation and reflection symmetry. The stress need have no differential formula. With only integrable stress the ambiguity has dimension thirty. A finite first absolute spatial moment leaves one free coefficient. A finite second moment fixes it, and even sublogarithmic growth of the truncated second moment suffices. The proof uses harmonic moments of degrees two through four. An arbitrary cubic in the class can be recovered from $675$ real scalar force readings on any open patch of a single sufficiently small sphere of transfers. This count is optimal. For general prescribed forces we characterize the attainable stress moments and compute the sharp logarithmic cost of the first failed condition in a weighted square norm.
\end{abstract}


\section{Introduction}

A wave packet can carry its full free energy while the measured quadratic force on a second wave vanishes. Can the discrepancy be removed by reassigning the stress of the first wave? The answer depends on how far the reassigned stress extends in space. Even when the integrated force has the correct normalization, a stress with finite absolute integral and finite first moment can give the wrong cubic coupling.

Here is the ambiguity in a simple form. For a symmetric transverse traceless field $Q$ define
\begin{equation}\label{eq:UV}
 U=Q_{ij}\partial_i Q:\partial_j Q,\qquad
 V=Q_{ij}\partial_b Q_{ia}\partial_a Q_{jb}.
\end{equation}
Repeated spatial indices are summed, and the colon contracts both matrix indices. At the level of the spatial integral of the force, the actions with cubic densities
\begin{equation}\label{eq:family}
                         g(U+bV)
\end{equation}
all give the same answer. Their first spatial moments in the harmonic tests below agree as well. At the next order a rank-four trace-free tensor appears. A mismatch forces a stress with at least logarithmically divergent second absolute moment. The only coefficient avoiding this obstruction for all packets is $b=2$.

We prove that the one-parameter ambiguity at first order is exhaustive even if arbitrary constant tensors are allowed as coefficients. The inputs are a free wave equation, the energy measured in one fixed field coordinate, and a comparison of the projected force with a conserved stress. The comparison can be restricted to arbitrarily small nonzero spatial transfers. The two incident waves are free. The momentum and frequency delivered to the receiver need not lie on its dispersion surface. This distinction allows one to test terms that radiation data alone can miss. The spatial Fourier projection used throughout differs from an algebraic projection at null infinity \cite{AB}.

\subsection{Relation to earlier work}

The gravitational self-coupling problem has several formulations. Deser \cite{Deser} uses a first-order field formulation in a bootstrap from the free theory. Boulanger, Damour, Gualtieri and Henneaux \cite[Theorem 1.1]{BDGH} classify consistent gauge deformations under locality, Poincar\'e invariance and a two-derivative bound, modulo field redefinitions. Barcel\'o, Carballo-Rubio and Garay \cite{BCG} exhibit a family of couplings and examine the role of the internal gauge symmetry. Section~\ref{sec:geometry} displays its reduction to \eqref{eq:family}. Amplitude approaches include the soft-graviton argument of Weinberg \cite{Weinberg} and the factorization analysis of Pajer, Stefanyszyn and Supe\l{} \cite{PSS}. Our comparison uses spatial moments in a fixed frame. It makes no assumption of a Lorentz-covariant stress operator on one-particle states of the kind considered in \cite{WW}.

Both the target vertex and a conserved stress realizing it have precedents. For the tensor interaction in an exponential coordinate see Maldacena \cite[\S3.5]{Maldacena} and Gao et al.\ \cite[Eq.~(15)]{Gao}. The stress constructed in Section~\ref{sec:representative} agrees on the free waves with the Belinfante tensor of Butcher, Hobson and Lasenby \cite[Eq.~(26)]{BHL}, up to normalization. We give the comparison explicitly. Our question is which observations select this interaction when the stress itself is unknown.

Conservation relates integrated stress to the second time derivative of the energy quadrupole. Higher symmetrized moments also enter multipole expansions \cite[Eq.~(72)]{Ross}. At order zero the vanishing integral of a stress difference with zero double divergence is an instance of the cocanceling operator criterion \cite[Prop.~2.1]{VS}. We need an inverse statement. Only the transverse traceless part of the stress at nonzero momentum and its double divergence are prescribed. We ask exactly which spatial moments an extension can have.

Within the \emph{Relational Dynamics} project, \cite[Vol.~14, P562--P569 and P576--P578]{RD} gives a directional test, an order-zero logarithmic obstruction and an example attaining that growth. The starting cubic calculation \cite[Vol.~14, P579--P581]{RD} selects $U+2V$ for pairwise Euclidean contractions using finite-order differential currents and stresses at all transfers. We retain its measured energy and prove the required identities here. We remove the contraction restriction, allow a different stress for each packet, and determine the precise moment at which uniqueness holds. The proof for general coefficients is analytical. A finite calculation over integers modulo a prime provides an independent check in Appendix~\ref{sec:ranks}.

The linear inverse problem in \cite{RD05}, the identification of a common matter metric in \cite{RD06}, and the variational reconstruction on metric jets in \cite{RD08} require different input. The response studied in \cite{RD11} is bilinear in prescribed conserved sources. Here one source must carry the energy of the very field receiving the force. We assume neither a metric action with lapse and shift nor a matter calibration fixing the coupling.

\section{The self-coupling test}\label{sec:main}

Work on $\R_t\times\R^3_x$ in units with wave speed one. The fields in the free test class are real symmetric matrices with
\begin{equation}\label{eq:free}
  \tr Q=0,\qquad \partial_i Q_{ij}=0,\qquad \ddot Q=\Delta Q .
\end{equation}
At one time both Cauchy data have smooth Fourier transforms of compact support disjoint from zero. They are otherwise arbitrary subject to the two spatial conditions. We take the free Lagrangian and measured energy to be
\begin{equation}\label{eq:energy}
 L_2=\tfrac12(|\dot Q|^2-|\nabla Q|^2),\qquad
 e=\tfrac12(|\dot Q|^2+|\nabla Q|^2).
\end{equation}
The comparison current and stress
\begin{equation}\label{eq:reference}
 f^0_i=-\dot Q:\partial_iQ,\qquad
 S^0_{ij}=G_{ij}+\delta_{ij}L_2,\qquad G_{ij}=\partial_i Q:\partial_jQ
\end{equation}
satisfy $\dot e+\divv f^0=0$ and $\dot f^0+\divv S^0=0$ by differentiation. We write $(\divv S)_j=\partial_i S_{ij}$.

A candidate $L_3$ is any real homogeneous cubic differential polynomial in $Q$ with constant coefficients and at most two derivatives \emph{in total} per monomial. Spatial and temporal derivatives both count. We identify densities whose spacetime integrals agree for all smooth transverse traceless (TT) fields compact in time and Schwartz in space, without imposing the wave equation. This quotient includes integration by parts. Nonlinear changes of field variables are outside the quotient. Take the symmetric Euler derivative $F=\delta\int L_3/\delta Q$ before the final TT projection and then use \eqref{eq:free} for accelerations. The force sign corresponds to $\ddot Q-\Delta Q=\Pi F$ to quadratic order.

Use the spatial transform $\wh B(k)=\int e^{-\ii k\cdot x} B(x)\,\dd x$. For $k\ne0$ put $n=k/|k|$, $P_n=I-nn^\top$ and
\begin{equation}\label{eq:proj}
           \Pi_n A=P_n A P_n-\tfrac12 P_n\tr(P_n A).
\end{equation}
Write $\Pi$ for this spatial multiplier away from zero. Fix a real $g\ne0$ throughout.

\begin{definition}[Stress test at order $\sigma\ge0$]
For every free packet there must exist a vector current $f$ and a symmetric spatial stress $S$ satisfying in distributions
\begin{equation}\label{eq:conservation}
 \dot e+\divv f=0,\qquad \dot f+\divv S=0,\qquad
 \Pi_n\wh S(k)=\Pi_n\wh F(k)/g\quad (0<|k|<r_0)
\end{equation}
for some $r_0>0$ which may depend on the packet. For every real time test $\eta\in C_c^\infty(\R)$, $\bar S=\int\eta(t)S(t)\,\dd t$ must be a locally finite tensor measure of polynomial growth in total variation, with
\begin{equation}\label{eq:budget}
   \liminf_{R\to\infty}
     \frac{1}{\log R}\int_{1<|x|<R}|x|^\sigma\,\dd|\bar S|(x)=0 .
\end{equation}
The norm on symmetric matrices is the Frobenius norm. We also consider the stronger version requiring $\int(1+|x|)^\sigma\,\dd|\bar S|<\infty$.
\end{definition}

Equivalent actions give the same projected force. Indeed first vary their difference on TT histories and then localize the test in Fourier space away from zero using the smooth TT projector. This also shows why a representative of the unprojected derivative is sufficient. No instantaneous formula, positivity condition on the stress, or fixed differential order is required of $f,S$. Localization refers to the specified spatial bound. It does not assert light-cone support.

\begin{theorem}[Cubic selection and the critical moment]\label{thm:main}
For the full constant-coefficient class above, either version of the stress test gives the following list of integrated actions.
\begin{enumerate}
\item For $\sigma\ge2$ the unique cubic is $g(U+2V)$.
\item For $1\le\sigma<2$ the complete list is $g(U+bV)$, $b\in\R$. Each member admits both conservation laws and the projected equality at all nonzero transfers, with a current local in time and stress $O((1+|x|)^{-5})$ on bounded time intervals.
\item For $0\le\sigma<1$ the space of admissible actions is affine of dimension $30$.
\end{enumerate}
Throughout the classification one may choose a current given by a quadratic differential formula. In the unique case one quadratic differential formula for $f,S$ works for all packets. No rotational or reflection invariance of $L_3$ is assumed.
\end{theorem}

Theorems~\ref{thm:finite} and \ref{thm:radius} show that $675$ real scalar force readings suffice to recover an arbitrary cubic in the quotient, even on one sphere of nonzero transfers. Only input frequencies in a prescribed pair of opposite open balls are needed. The proof first characterizes the moments attainable under the two Fourier constraints obtained from \eqref{eq:conservation}. It then computes the kernel of the resulting tests on cubic actions. The scalar $g$ specifies how force is compared to stress. Its value remains free. The density in \eqref{eq:energy} is fixed in a definite field coordinate. Replacing it by another local density with the same total energy requires a separate check.

\section{Which spatial moments can a conserved stress have?}\label{sec:moment}

This section also applies to forces unrelated to a cubic action. Let $A$ be the prescribed unprojected stress reading, so $A=F/g$ in the application. Assume $A,S^0$ are real symmetric Schwartz fields, smooth in time with locally uniform Schwartz bounds, and $e,f^0,S^0$ obey the two conservation laws. Set
\begin{equation}\label{eq:B}
 B=S^0-A,\qquad W=S-A .
\end{equation}
The necessary spatial equations after time testing, with bars suppressed, are
\begin{equation}\label{eq:W}
    k^\top\wh W(k)k=k^\top\wh B(k)k,\qquad
    \Pi_n\wh W(k)=0 \quad (0<|k|<r_0).
\end{equation}
The first follows by eliminating the current and holds at all $k$. The second concerns only the indicated punctured ball.

For a nonnegative integer $j$, take the homogeneous Taylor coefficients with real moment convention
\begin{equation}\label{eq:taylor}
 B_j(k)=\frac{1}{j!}\int (k\cdot x)^j B(x)\,\dd x,\qquad
 \wh B(k)\sim\sum_{j\ge0}(-\ii)^j B_j(k).
\end{equation}
Here the series denotes Taylor jets only. Decompose uniquely
\begin{equation}\label{eq:division}
 k^\top B_j(k)k=|k|^2 P_j(k)+H_{j+2}(k),\qquad \Delta_k H_{j+2}=0,
 \quad h_j(n)=H_{j+2}(n).
\end{equation}
The polynomials have the degrees indicated by their subscripts. For example, the decomposition follows by splitting symmetric tensors orthogonally into their trace-free part and the image of multiplication by the metric. We use $\av{\cdot}$ for the probability average on the sphere.

\begin{theorem}[Harmonic moment criterion]\label{thm:criterion}
Let $d=\lfloor\sigma\rfloor$. For one prescribed smooth history the stress test with reading $A$, in either version, holds precisely when
\begin{equation}\label{eq:h}
                     h_0=h_1=\cdots=h_d=0
\end{equation}
at every time. Equivalently, for each homogeneous harmonic polynomial $Y$ of degree $2$ through $d+2$,
\begin{equation}\label{eq:measurement}
       \int \partial_i\partial_j Y(x)\, A_{ij}(t,x)\,\dd x
        =\frac{\dd^2}{\dd t^2}\int Y(x)e(t,x)\,\dd x ,
\end{equation}
provided the indicated energy moments and integrations by parts exist, as they do for \eqref{eq:energy}. In the sufficient direction the projected equality holds at all nonzero transfers.

If $j$ is the first failed order at a time, there is a time test for which every polynomial-growth measure solving the two spatial equations satisfies
\begin{equation}\label{eq:log}
  \liminf_{R\to\infty}\frac{1}{\log R}
       \int_{1<|x|<R}|x|^j\,\dd|\bar S|>0 .
\end{equation}
When the lower orders vanish throughout the history, a completion attaining $O(\log R)$ at this order exists.
\end{theorem}

The equality \eqref{eq:measurement} follows from \eqref{eq:h} by testing the coefficients of \eqref{eq:division} against all symmetric trace-free tensors of rank $j+2$. Indeed for $Y=T:x^{\otimes(j+2)}$, contraction of the polynomial coefficients with $T$ gives $\int \nabla^2Y:B/(j+2)!$. Two integrations by parts and $\ddot e=\partial_i\partial_j S^0_{ij}$ finish both directions. The Hessian of $Y$ is trace-free and divergence-free. The tests are therefore insensitive to changes of the force by a trace or a symmetric gradient. They are also unchanged if the measured energy is altered by a spatial Laplacian of a Schwartz function. A change by a general divergence need not share this property.

\subsection{A mask for one moment}

The difficulty with using \eqref{eq:measurement} directly is that a polynomial Hessian samples zero momentum, where the projection is undefined. The next construction uses only nonzero momenta.

\begin{lemma}[Angular cancellation]\label{lem:mask}
Fix $j\ge0$, put $p=j+2$, and write $h(n)=T:n^{\otimes p}$ for a real harmonic of degree $p$, with $T$ symmetric and trace-free. Define on the sphere
\begin{align}
 D_{ab}&=T_{ab i_1\ldots i_j}n_{i_1}\cdots n_{i_j},\qquad
 b=Dn,\qquad R=bn^\top+nb^\top,\qquad B_* =h nn^\top,\nonumber\\
 \alpha&=\frac{2p(p-1)}{(p+1)(p+2)},\quad a=1-\alpha/2,\qquad
 M=B_*-\alpha\Pi_n D .\label{eq:M}
\end{align}
Then $M$ has only spherical harmonic degrees $p$ and $p+2$ entrywise. More explicitly,
\begin{equation}\label{eq:C}
 C=B_*-\frac{hI+pR}{2p+3}+wD,\quad
 w=\frac{p(p-1)}{(2p+1)(2p+3)},\quad M_{p+2}=aC,\quad M_p=M-aC .
\end{equation}
\end{lemma}
\begin{proof}
Use the homogeneous polynomial extensions of the displayed products before combining degrees. Then $\Delta R=4(p-1)D$, $\Delta B_*=2hI+2pR$ and $h,b,D$ are harmonic. For a solid harmonic $Y_l$,
\[
 \Delta(|k|^{2q}Y_l)=2q(2l+2q+1)|k|^{2q-2}Y_l.
\]
It follows that $R_p=R-uD$ for $u=2(p-1)/(2p-1)$. The lower components of $B_*$ are $(hI+pR_p)/(2p+3)$ and $vD$ with $v=p(p-1)/[(2p-1)(2p+1)]$. Subtraction leaves $C$. Finally
\[
 M=aB_*+\alpha R-\alpha D-\alpha hI/2,\qquad av+\alpha u-\alpha=0 .
\]
This cancels the component of degree $p-2$.
\end{proof}

\begin{proof}[Necessity and the logarithmic lower bound in Theorem~\ref{thm:criterion}]
Time test first. If $h_j$ is nonzero at one time, a smooth time average has nonzero $h_j$. Use this averaged $h=h_j$ in the lemma. Choose a nonnegative smooth radial $\chi$ supported in $1<|k|<2$, normalized by $\int |k|^j\chi(k)\,\dd k=1$. Write $\chi_r=r^{-3}\chi(\cdot/r)$ and
\begin{equation}\label{eq:kernel}
 K_r(x)=\ii^j r^{-j}\int e^{-\ii k\cdot x}\chi_r(k) M(n)\,\dd k
       =r^{-j} K_1(rx).
\end{equation}
These are real Schwartz matrices by parity. For $2r<r_0$, \eqref{eq:W} gives
\begin{align}
 I_r:=\int K_r:\dd W
 &=\ii^j r^{-j}\int\chi_r(k)h(n)\, n^\top\wh B(k)n\,\dd k
   =\av{h^2}+O(r).\label{eq:read}
\end{align}
In fact the lower Taylor coefficients have angular degrees strictly below $p$, and the degree $p$ part at order $j$ is exactly $h$. This argument only pairs distributions against smooth annular tests. In particular it does not assume continuity of $\wh S$ at zero.

By Lemma~\ref{lem:mask}, $K_1(x)=O(|x|^{j+2})$ at zero. Fix $r_*<\min(1,r_0/2)$ and put $Z_L=\int_{1/L}^{r_*} K_r\,\dd r/r$. For $L>1/r_*$ we have
\begin{equation}\label{eq:bounds}
 |Z_L(x)|\le C |x|^j,\qquad
 |Z_L(x)|\le C_N |x|^j (|x|/L)^{-N}\quad(|x|>L).
\end{equation}
Both follow by integrating in $r|x|$. Take $L=R^\gamma$, $0<\gamma<1$. If $|W|(B_R)\le C(1+R)^m$, the pairing outside $B_R$ is $O(R^{m+j-N(1-\gamma)})$ by summing doubled annuli, hence $o(1)$ for large $N$. The unit ball costs $O(1)$. Integrating \eqref{eq:read} gives $\av{h^2}\log L+O(1)$. This proves \eqref{eq:log} for $W$ and hence for $S$, since $A$ is Schwartz. For $j\le\sigma$ this violates \eqref{eq:budget}.
\end{proof}

\subsection{Constructing the missing entries}

\begin{proof}[Sufficiency in Theorem~\ref{thm:criterion}]
Use the scalar completion
\begin{equation}\label{eq:scalar}
    \wh W(k)=I\,n^\top\wh B(k)n,\qquad S=A+W .
\end{equation}
Take the bounded multiplier at the origin by local integration. This solves \eqref{eq:W} everywhere required. If \eqref{eq:h} holds, the terms through order $d$ in the multiplier are polynomials $(-\ii)^j P_j I$. Remove them with a smooth compact cutoff equal to one near zero. The remainder on a small annulus of radius $\rho$ has derivatives of order $m$ bounded by $C_m\rho^{d+1-m}$. A dyadic partition, rescaling and integration by parts give for its inverse on each annulus the bound
\[
                 C_N\rho^{d+4}(1+\rho|x|)^{-N}.
\]
Summing above and below $\rho=1/|x|$ gives $O((1+|x|)^{-d-4})$. The terms away from zero are rapidly decreasing. Spatial derivatives gain the corresponding powers of decay, and time derivatives preserve the estimates on bounded time intervals. Thus all absolute moments of order $\sigma<d+1$ exist. If only orders below $j$ vanish, the same argument starting at order $j$ gives $O((1+|x|)^{-j-3})$, proving the logarithmic upper bound.

Since $\divv\divv(S-S^0)=0$, take
\begin{equation}\label{eq:primitive}
             f=f^0-\int_{t_0}^t \divv(S-S^0)(u)\,\dd u .
\end{equation}
The correction has zero divergence and gives the required momentum equation. This construction allows memory in the current. In Section~\ref{sec:representative} we remove that freedom for the entire one-parameter family by an explicit instantaneous formula.
\end{proof}

\begin{corollary}[All moments]\label{cor:all}
If all the harmonic tests hold, the scalar completion is Schwartz in space. For $B$ compactly supported at a fixed time, its correction $W$ then vanishes on the unbounded component of the complement of $\supp B$.
\end{corollary}
\begin{proof}
The decay argument applies to every order. Equivalently $W=I p_B$ with $p_B=-\partial_i\partial_j[(4\pi|\cdot|)^{-1}*B_{ij}]$. Outside a ball containing the support, expand the Newton kernel in convergent homogeneous harmonic polynomials of the source variable. Each coefficient pairs to zero against $\partial_i\partial_j B_{ij}$ by \eqref{eq:division}, including degrees zero and one by integration by parts. Harmonic unique continuation gives the assertion.
\end{proof}

For a directional example, add the two real quadratures of a complex free wave with a single time-frequency sign. Parseval gives
\[
        \int S^0\,\dd x=\int_{\R^3}\theta\theta^\top\,\dd E(\xi),
        \qquad \theta=\xi/|\xi|,
\]
where $\dd E=|\xi|^2|\wh Q(\xi)|^2\,\dd\xi/(2\pi)^3$ for the complex field at one time. The integrated pressure cancels. In a narrow double cone about one axis the right side has a nonzero trace-free part. A vanishing reading $A$ already fails at order zero, so an integrable stress cannot account for it. This recovers the continuum obstruction of \cite[Vol.~14, P565--P567]{RD} without identifying any microscopic dynamics with the cubic theory.

\section{A conserved stress and the remaining coefficient}\label{sec:representative}

\subsection{Why the reference stress must be improved}

Forcing with $\Pi G$ itself has a variational problem already at a fixed time \cite[Vol.~14, P579]{RD}. A spatial cubic potential with this derivative would give a symmetric trilinear integral upon polarization. Up to a constant it would be $\int X_{ij}\partial_iY:\partial_jZ$. At respective momenta $-e_1-e_2,e_1,e_2$, take
\[
 X=(e_1-e_2)(e_1-e_2)^\top-2e_3e_3^\top,\qquad
 Y=\diag(0,1,-1),\quad Z=\diag(1,0,-1).
\]
All are TT at their own momenta. The symbol gives $1$, whereas interchanging the first two slots gives $3$. This evaluation is justified by complex polarization and smooth projected Fourier bumps shrinking about the three momenta, with their common nonzero scalar convolution divided out. The force must have freedom to differ from this particular stress.

\begin{proposition}[Local solution]\label{prop:local}
Put $L_*=g(U+2V)$. On free waves, its force satisfies \eqref{eq:conservation} at all nonzero transfers with the following representative. Define
\begin{align}
 R^U_{ij}&=-2\partial_a\partial_b(Q_{ab}Q_{ij}),\nonumber\\
 R^V_{ij}&=\partial_a\partial_b(Q_{ia}Q_{jb})
       -\partial_b(Q_{il}\partial_j Q_{lb}+Q_{jl}\partial_i Q_{lb}),\label{eq:variation}\\
 R&=R^U+2R^V,\qquad v_j=\partial_b(Q_{jl}Q_{lb}),\quad
 Z=Q\dot Q-\dot Q Q.\nonumber
\end{align}
Then
\begin{equation}\label{eq:improvement}
 S^*_{ij}=S^0_{ij}+R_{ij}+\partial_i v_j+\partial_jv_i,\qquad
 f^*_j=f^0_j+\partial_b Z_{jb}.
\end{equation}
\end{proposition}
\begin{proof}
The variation in the undifferentiated slot of $U$ gives $G$, and the two remaining variations together give $-2\partial_a(Q_{ab}\partial_bQ_{ij})=R^U_{ij}$. For $V$ the first slot contributes $\partial_b Q_{ia}\partial_a Q_{jb}=\partial_a\partial_b(Q_{ia}Q_{jb})$. Integrating the remaining variations by parts and symmetrizing gives the last two terms of $R^V$. Thus $F_*/g=G+R$ on the constrained inputs. Both the scalar pressure and the symmetric gradient in \eqref{eq:improvement} have zero projection.

The correction to $f^0$ is divergence-free by antisymmetry of $Z$. In $\partial_i R_{ij}$ the terms $-2\partial_i\partial_a\partial_b(Q_{ab}Q_{ij}-Q_{ia}Q_{jb})$ cancel by relabeling. The others are evaluated by
\begin{align*}
 2\partial_i\partial_b(Q_{il}\partial_j Q_{lb})&=\partial_j\partial_i v_i,\\
 2\partial_i(Q_{jl}\partial_i Q_{lb})&=\Delta(Q_{jl}Q_{lb})+
                 Q_{jl}\Delta Q_{lb}-(\Delta Q_{jl})Q_{lb}.
\end{align*}
For the first, interchange the two summed derivative indices in one copy of the left product. In the second line the last two terms equal $\dot Z_{jb}$. This gives $\partial_i(S^*_{ij}-S^0_{ij})=-\partial_b\dot Z_{jb}$ as required.
\end{proof}

For comparison with \cite[Eq.~(26)]{BHL}, use signature $(-+++)$, $h_{0\mu}=0$ and $h_{ij}=Q_{ij}$ in that paper, writing $\bar t$ for their trace-reversed Belinfante tensor. The free field equation and the TT conditions give
\begin{align*}
 4\kappa\bar t_{00}&=|\dot Q|^2,\qquad
 4\kappa\bar t_{0i}=\dot Q:\partial_i Q-\partial_b Z_{ib},\\
 4\kappa\bar t_{ij}&=G_{ij}+R_{ij}+\partial_i v_j+\partial_jv_i .
\end{align*}
Indeed the spatial correction to $G$ in their expression is
\[
 2\big(\partial_a Q_{bi}\partial_b Q_{ja}
 -\partial_a Q_{b(i}\partial_{j)}Q_{ab}
 +Q_{ab}\partial_a\partial_{(i}Q_{j)b}
 -Q_{ab}\partial_a\partial_b Q_{ij}\big)
\]
with unit-weight symmetrization. Expanding \eqref{eq:variation} and $v$ gives the same expression. The first pair cancels under the trace by relabeling, and the other two traces vanish by the TT conditions. Undoing trace reversal yields
\[
                 (e,f^*_i,S^*_{ij})=4\kappa(t_{00},-t_{0i},t_{ij}).
\]
This comparison concerns a specific free-field representative in TT coordinates.

\subsection{A family with the same first two harmonic tests}

For $L_b=g(U+bV)$, its reading is $G+R^U+bR^V$. There is a useful completion with no time integral, given by
\begin{align}
  S_b&=S^0+\tfrac b2(S^*-S^0)+(1-\tfrac b2)\Pi R^U,\nonumber\\
  f_b&=f^0+\tfrac b2(f^*-f^0).\label{eq:subcritical}
\end{align}
The projected tensor $\Pi R^U$ is defined by locally integrating its multiplier. It is divergence-free, so both conservation laws follow. Projection gives the claimed reading. The two derivatives outside the product in $R^U$ imply symbol bounds $O(|k|^{2-m})$ for derivatives of order $m$ of $\wh{\Pi R^U}$ near zero. The dyadic estimate of Section~\ref{sec:moment} gives decay $O((1+|x|)^{-5})$. This proves sufficiency through every order $\sigma<2$ for the family.

\begin{proposition}[The fourth harmonic]\label{prop:fourth}
For $B=S^0-F_b/g$, $h_0=h_1=0$ and
\begin{equation}\label{eq:fourth}
 h_2(n)=(2-b)\,\mathcal P_4\left[\int_{\R^3}
                         (n^\top Q(x)n)^2\,\dd x\right].
\end{equation}
Here $\mathcal P_l$ retains spherical harmonics of degree $l$. There are packets for which the displayed fourth harmonic of the square is nonzero.
\end{proposition}
\begin{proof}
By \eqref{eq:improvement} the $b=2$ reading passes all orders, and $B-B|_{b=2}=(2-b)R^V$. Double divergence of the last two terms in $R^V$ gives $-\Delta\partial_i v_i$, by the first product identity in the preceding proof. This contributes a multiple of $|k|^2$ in \eqref{eq:division}. The first term gives $-k_i k_j k_a k_b\wh{Q_{ia}Q_{jb}}$. Its degree-four contribution to $k^\top\wh R^V k$ comes with $(-\ii)^2$ in \eqref{eq:taylor}, proving the sign in \eqref{eq:fourth}.

For explicit data, project $X=\diag(1,-1,0)$ onto the TT planes in small Fourier balls about $\pm e_3$ and multiply by real even smooth bumps of fixed $L^2$ norm. Take zero velocity. By Parseval the integral polynomial approaches a positive multiple of $(n_1^2-n_2^2)^2$ as the balls shrink. The latter has nonzero fourth harmonic since its homogeneous extension takes value four at $(1,\ii,0)$, where every multiple of $k^\top k$ vanishes. Thus fixed sufficiently small balls suffice.
\end{proof}

Equation \eqref{eq:fourth} distinguishes every value of $b$ with a single suitable packet once membership in the family is known. For example, with $J=\mathcal P_4\int(n^\top Qn)^2\,\dd x\ne0$,
\begin{equation}\label{eq:stableb}
       b=2-\frac{\av{h_2 J}}{\av{J^2}},\qquad
       |\Delta b|\le\frac{\|\Delta h_2\|_{L^2(\dd\sigma)}}{\|J\|_{L^2(\dd\sigma)}} .
\end{equation}
Here $\dd\sigma$ denotes probability area and $J$ is held fixed. The error constant is attained by errors parallel to $J$.

\subsection{A direct proof for orthogonally invariant densities}

We first prove the selection under the pairwise contraction hypothesis of \cite[Vol.~14, P580]{RD}. A trace on one TT field vanishes. With no spatial derivatives the contractions form a triangle, giving $\tr Q^3$ and $\tr(Q\dot Q\dot Q)$ up to parts. The term with one time derivative is a total derivative. An odd number of spatial derivatives cannot be paired. With two spatial derivatives, contracting them together gives $C_0=\tr(Q\partial_iQ\partial_iQ)$. Otherwise the path of contracted indices from one derivative to the other goes through one or three matrices. A two-matrix path leaves a trace. For the one-matrix path integrate by parts onto the two remaining fields, giving $U$. On the three-matrix path move each derivative to the opposite end, giving $V$ up to sign since differentiation on its own end is zero.

In dimension three, $2\int C_0=-\int(U+V)$. Indeed $\epsilon_{ikm}\epsilon_{jln}\partial_k\partial_l Q_{mn}=-\Delta Q_{ij}$ on TT fields. Contract with $\operatorname{adj} Q=Q^2-I\tr(Q^2)/2$ and integrate. The right side gives $2\int C_0$. Expanding the cofactor on the left gives
\[
             \int\partial_k\partial_l Q_{mn}(Q_{kl}Q_{mn}-Q_{kn}Q_{ml}).
\]
Integrating the first term once and the second twice gives the claimed identity.

Write $L_3/g=aU+bV+d\tr(Q\dot Q\dot Q)+l\tr Q^3$. The order-zero harmonic test requires $\int(F/g-G)$ to be scalar. At $Q=0$ the velocity contribution is $-d\int\dot Q^2$, forcing $d=0$ by packets with polarization near $X$ as in Proposition~\ref{prop:fourth}. Next dilate arbitrary initial positions by $Q(x)\mapsto Q(\lambda x)$. The term $3l\int Q^2$ scales as $\lambda^{-3}$ and the derivative terms as $\lambda^{-1}$. The same example forces $l=0$. Both $R$ terms in \eqref{eq:variation} integrate to zero. Taking a packet with nonscalar $\int G$ gives $a=1$. Proposition~\ref{prop:fourth} now forces $b=2$ at order two, and \eqref{eq:subcritical} proves sharpness. This argument applies to all orthogonally invariant contractions, since pairs of alternating symbols reduce to Kronecker deltas.

\section{Selection with arbitrary constant tensors}\label{sec:classification}

We now remove the symmetry assumption on the coefficients. Subtract the solution $g(U+2V)$ of Proposition~\ref{prop:local}. For the difference the tests are homogeneous in its Euler derivative. They are well defined on the action quotient. Indeed a zero action on TT fields has zero projected derivative against every TT variation, also at each time by time localization. With zero energy, zero comparison stress and zero actual stress, Theorem~\ref{thm:criterion} then gives all homogeneous harmonic identities for this zero action. At order zero the condition on the difference is
\begin{equation}\label{eq:meanforce}
              \int_{\R^3} A:F\,\dd x=0
                  \qquad(A\in E:=\Sym_0(\R^3)),
\end{equation}
where $E$ denotes the five-dimensional space of trace-free symmetric matrices. In this section $F$ is the difference of the Euler derivatives. We first reduce \eqref{eq:meanforce} to a space of alternating forms. The next harmonic degree reduces this space to a line.

\subsection{Lifting a bilinear identity}

For $p\ne0$ put $D_p X=Xp$ and $T_p=\ker(D_p:E\to\R^3)$.

\begin{lemma}[Lifting the two TT slots]\label{lem:jetlift}
Let $B_p(X,Y)$ be bilinear on $E$ with coefficients homogeneous polynomials of degree $d$ in $p$. If it vanishes on $T_p\times T_p$ for every real $p\ne0$, then
\begin{equation}\label{eq:jetlift}
 B_p(X,Y)=(Xp)\cdot C_p(Y)+(Yp)\cdot D'_p(X),
\end{equation}
where the two vector-valued maps have polynomial coefficients of degree $d-1$. In degree zero this means $B=0$. For symmetric or alternating $B$ one may take $D'=\pm C$, respectively.
\end{lemma}

\begin{proof}
On each coordinate chart $p_i\ne0$, $D_p$ has a right inverse with only powers of $p_i$ in the denominator. For instance, write $p=(p_1,r)$ and
$X=\left(\begin{smallmatrix}-\tr Y&u^\top\\u&Y\end{smallmatrix}\right)$.
To solve $Xp=(b_1,b')$ put $u=(b'-Yr)/p_1$ and solve
\[
 (p_1^2 I+rr^\top):Y=r\cdot b'-p_1 b_1 .
\]
The entries on the left generate an ideal containing
$p_1^4=p_1^2(p_1^2+p_2^2)-p_2^2(p_1^2+p_3^2)+(p_2p_3)^2$,
as required. For a symmetric unknown the off-diagonal entry contributes twice, which does not affect this argument. Splitting both arguments with this inverse proves \eqref{eq:jetlift} on each chart, since the term with both arguments in $T_p$ vanishes. These are rational identities.

On a pair of charts the difference of two representations has the unique form
\[
 \Delta C_p(Y)=M_{ij}Yp,\qquad
 \Delta D'_p(X)=-M_{ij}^\top Xp .
\]
Indeed the first difference kills $T_p$ by surjectivity in the other slot, and similarly for the second. The right inverses show that only the two chart denominators occur. The matrices satisfy $M_{ij}+M_{jk}=M_{ik}$, taking differences in the order $j-i$. Write $M_{ij}=M_j-M_i$ with each $M_i$ using only $p_i$ in its denominator. To see this, work one Laurent monomial at a time. Pick an index $l$ outside its set of negative exponents, which has size at most two. Use its coefficient in $M_{li}$ for $M_i$, taking $M_{ll}=0$. This respects the denominators and gives the required difference. Subtract these adjustments from the local representatives. The common coefficients have no denominators, since the three single-coordinate localizations intersect in the polynomial ring. Taking the degree $d-1$ part and averaging with the exchanged formula proves the assertions.
\end{proof}

\subsection{The kernel of the integrated test}

Moving second derivatives by parts leaves six types, according to the numbers of positions $Q$, velocities $\dot Q$ and first spatial derivatives. We use a trilinear coefficient $C$ separately for each type, symmetrized in identical slots. A subscript $p$ denotes contraction of one spatial derivative index with $p$, so $C_p=\sum_i p_i C_i$. All coefficient identities below are real and multilinear.

Polarize \eqref{eq:meanforce} at a fixed time and use two inputs $X$ at $p$, $Y$ at $-p$, with $X,Y\in T_p$. These symbol tests follow from arbitrary initial positions and velocities by complexification and localization. One may project the matrices onto the TT planes on shrinking balls, choose opposite smooth Fourier bumps with fixed product integral and pass to the limit by continuity. The output slot $A$ in \eqref{eq:meanforce} is arbitrary in $E$. Spatial integration removes its spatial derivatives. A derivative in its time slot acts by minus the time derivative on the product of the two inputs.

\paragraph{Two velocities.}
At zero position only $C(Q,\dot Q,\dot Q)$ contributes. The test reads
\[
        C(A,X,Y)-C(X,A,Y)-C(Y,A,X)=0 .
\]
By Lemma~\ref{lem:jetlift} at degree zero this holds on all of $E^3$. Permuting the three arguments gives $C=0$. This also removes all possible accelerations.

\paragraph{One velocity.}
Take $X$ as the velocity and $Y$ as the position. Separate the terms with and without a spatial derivative by rescaling $p$. For $C(Q,Q,\dot Q)$ one obtains $C(A,Y,X)=C(X,Y,A)$, again on all of $E^3$. Thus $C$ is fully symmetric and the density is a time derivative.

For $\sum_i C_i(Q,\partial_i Q,\dot Q)$ one obtains, up to a common factor,
\[
 T(A,Y,X)=C_p(A,Y,X)-C_p(X,Y,A)+C_p(Y,X,A)=0
                    \qquad (X,Y\in T_p).
\]
Lemma~\ref{lem:jetlift} gives $T=(Yp)\cdot B(A,X)+(Xp)\cdot D(A,Y)$ for constant bilinear maps. They may be chosen linear in the parameter $A$ by using a basis. Subtract $(Yp)\cdot D(X,A)$ from $C_p(A,Y,X)$, a term vanishing by the divergence condition. This leaves $T=(Yp)\cdot B'(A,X)$ for a modified $B'$. The defining formula always gives
\[
 T(A,Y,X)+T(A,X,Y)=T(Y,A,X)+T(X,A,Y).
\]
Set $X=Y$ and vary $p$. Then $X B'(A,X)=A B'(X,X)$. For $X\in T_n$ multiply on the left by $n^\top$ and vary $A$. Surjectivity of $D_n$ gives $B'(X,X)=0$. Polarize on $T_n$ and apply Lemma~\ref{lem:jetlift} at degree zero to conclude this for every $X$. Invertible $X$ are dense, so $B'=0$.

Now $T=0$ identically. Expanding its two left-hand terms in the preceding identity shows that $C_p$ is alternating in its last two slots. The cyclic sum of $C_p$ then vanishes by $T=0$. The density integrates to zero. Indeed with $Y=\partial_i Q$, $X=\dot Q$, the difference
\[
 \partial_i C_i(Q,Q,X)-\partial_t C_i(Q,Q,Y)
 = C_i(Y,Q,X)-C_i(X,Q,Y)+2C_i(Q,Y,X)
 =3C_i(Q,Y,X)
\]
holds for each $i$ without summation.

\paragraph{Positions alone.}
Separate the three spatial degrees by rescaling. The derivative-free coefficient vanishes by Lemma~\ref{lem:jetlift} at degree zero. For $\sum_i C_i(Q,Q,\partial_i Q)$ the alternating version at degree one gives
\[
 C_p(A,Y,X)-C_p(A,X,Y)
   =(Xp)\cdot B(A,Y)-(Yp)\cdot B(A,X).
\]
Sum cyclically in $A,Y,X$ and vary $p$. Writing $w(A,Y)=B(A,Y)-B(Y,A)$, one gets
$Xw(A,Y)+Aw(Y,X)+Yw(X,A)=0$. For $A,Y\in T_n$ contract with $n$ and vary $X$, giving $w(A,Y)=0$. Lemma~\ref{lem:jetlift} gives $w=0$. Subtracting $(Xp)\cdot B(A,Y)$ from $C_p(A,Y,X)$ therefore preserves symmetry in $A,Y$ and leaves a fully symmetric coefficient. This is again a total derivative modulo transversality.

Finally write the spatial two-derivative term as $\sum_{ij} C_{ij}(Q,\partial_i Q,\partial_j Q)$ with symmetry under joint exchange of the last two slots and $i,j$. Its test is the vanishing of $\sum p_i p_j C_{ij}(A,X,Y)$ on $T_p\times T_p$. Lemma~\ref{lem:jetlift} at degree two expresses this sum as $(Xp)\cdot B_p(A,Y)+(Yp)\cdot B_p(A,X)$. Subtract precisely these divergence terms from the density, using one derivative on each of the last two factors. The remaining coefficients are antisymmetric in $i,j$ and hence in the last two slots. Under this antisymmetric contraction integration by parts interchanges the first and second slots with a minus sign, since the second derivatives cancel. Thus we may fully alternate and write the remaining density as
\begin{equation}\label{eq:alternating}
       \frac16\epsilon_{ijk}\,\Omega_i(Q,\partial_j Q,\partial_k Q),
           \qquad \Omega_i\in\bigwedge\nolimits^3 E^* .
\end{equation}
There are $3\binom53=30$ parameters. All pass \eqref{eq:meanforce}, since the polarized derivative at zero transfer contains the cross product of opposite momenta. We prove independence on the action quotient below.

\subsection{The first moment leaves at most one parameter}

Varying \eqref{eq:alternating} gives $A:F=\epsilon_{ijk}\Omega_i(A,\partial_jQ,\partial_kQ)/2$ for $A\in E$. In the polarized Fourier symbol the derivative factors are proportional to $p\times(k-p)=p\times k$, where $k$ is the output momentum. In taking its first Taylor coefficient, derivatives of the input profiles therefore drop out. By \eqref{eq:division}, the vanishing first harmonic test implies
\begin{equation}\label{eq:omega}
       \sum_i(n\times \xi)_i\Omega_i(\xi\xi^\top,X,Y)=0
       \quad\text{for }\xi\in\C^3,\quad \xi^\top\xi=0,\quad X,Y\in T_n
\end{equation}
for every real unit $n$. Indeed evaluate the degree-three Taylor polynomial on the complex null cone and localize the two inputs at $\pm n$ as before. Only the polynomial is evaluated at complex arguments.

Fix an oriented orthonormal frame $u,v,n$, an orthonormal basis $X,Y$ of $T_n$, and put
\[
        L=nn^\top-I/3,\qquad W(w)=nw^\top+wn^\top
                         \quad (w\perp n).
\]
For $\xi=\alpha n+w$ with real $w\ne0$ and $\alpha=\pm\ii|w|$, the component of $\xi\xi^\top$ orthogonal to $T_n$ is $3\alpha^2 L/2+\alpha W(w)$. The component in the complexified $T_n$ makes no contribution by alternation. Separating the two signs in \eqref{eq:omega} gives
\[
 \big(\Omega_i(L,X,Y)\big)_i\parallel n,\qquad
 P_n\big(\Omega_i(W(w),X,Y)\big)_i\parallel w .
\]
In the second relation the map of $w$ is linear, hence a scalar on $n^\perp$.

Use a fixed orientation and the Frobenius inner product on $E$ to put $K_i=*\Omega_i\in\bigwedge^2 E^*$. The orthogonal basis $X,Y,L,W(u),W(v)$ shows that
\begin{equation}\label{eq:dualconditions}
 \big(K_i(W(u),W(v))\big)_i\parallel n,\qquad
 P_n\big(K_i(L,W(w))\big)_i=\lambda(n)\,n\times w .
\end{equation}
Indeed taking the complementary pair for $W(w),X,Y$ rotates $w$ by a quarter turn in the $u,v$ plane, up to a common sign and normalization.

A vector $m$ and a totally symmetric trace-free tensor $T$ of rank three parametrize an arbitrary alternating bilinear form on $E$ by
\begin{equation}\label{eq:twoform}
 K(A,B)=m\cdot\sum_j(Ae_j\times Be_j)
             + T_{abc}\epsilon_{cjk} A_{aj} B_{bk}.
\end{equation}
To check this parametrization evaluate the right side on $W(u),W(v)$ and on $L,W(w)$. The two values are
\[
 m\cdot n+2T(n,n,n),\qquad
 m\cdot(n\times w)+T(n,n,n\times w).
\]
In the first formula the tensor contraction gives $T(n,n,n)-T(u,u,n)-T(v,v,n)$. In the second the identity part of $L$ drops out. Harmonics of orders one and three in the first value recover $m,T$. This proves injectivity, and the dimensions agree since $3+7=\binom52$.

For the three forms $K_i$ collect the vectors as the rows of a matrix $M$ and the tensors into a vector-valued trilinear form $D$. The first condition in \eqref{eq:dualconditions} says
\[
             Mn+2D(n,n,n)=r(n)n .
\]
Differentiate on the sphere along $a\perp n$ and project. Combining this with the second condition for $a=n\times w$ gives
\[
 P_n(Ma+6D(n,n,a))=r(n)a,\qquad
 P_n(Ma+D(n,n,a))=\lambda(n)a .
\]
Thus $P_nM$ acts as a scalar on $n^\perp$ for every $n$. The three coordinate normals already imply that $M$ is scalar. It follows that the vector of harmonic cubics $D(p,p,p)$ is parallel to $p$ for every $p$. It equals $p\,b(p)$ for a homogeneous quadratic polynomial $b$, by cross multiplication and coprimality of the coordinate variables. Harmonicity gives $p\Delta b+2\nabla b=0$. Taking the divergence gives $5\Delta b=0$, hence $b=0$. This leaves only the scalar in $M$.

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
The space of triples in \eqref{eq:alternating} passing the first moment has dimension at most one. The density $V$ passes this test and the integrated one, so has a representative among these triples. It is nonzero on the action quotient by Proposition~\ref{prop:fourth}, since a zero projected force would pass every homogeneous test. Thus this line is exactly the span of the representative of $V$. Any triple giving the zero action must also belong to that line and hence vanish. This proves independence of all thirty parameters. Theorem~\ref{thm:criterion} now gives the thirty-dimensional freedom below order one. In fact \eqref{eq:alternating} has an unprojected force $F_\Omega$ with zero spatial mean in every component, by antisymmetry in the two derivatives. Choose its trace-free representative. The stress $S^*+\Pi F_\Omega/g$ and current $f^*$ work instantaneously. By the same dyadic estimate as for \eqref{eq:subcritical}, the added stress decays as $O((1+|x|)^{-4})$. Equation~\eqref{eq:subcritical} supplies every member of the line below order two. Proposition~\ref{prop:fourth} removes the line at order two, and Proposition~\ref{prop:local} supplies the unique solution at all higher orders.
\end{proof}

\subsection{How many scalar measurements suffice?}\label{sec:finite}

One can recover the whole cubic, even when it fails the stress test. The readings in this subsection concern the force itself with its known normalization. In this question a reading is a scalar linear functional of the unknown action. The spatial profile and its velocity may be chosen anew. We count real scalar outputs. A weighted average is one scalar reading and can itself require many point samples.

\begin{theorem}[Finite measurements in a restricted band]\label{thm:finite}
The action quotient has dimension $675$. Fix any open frequency ball $B$ with closure disjoint from zero. Cauchy data supported in $B\cup(-B)$ suffice. At a fixed time one can choose $645$ real scalar tests of harmonic degree two, $29$ more of degree three and one of degree four that together determine the cubic. They can all be replaced by projected force averages on a common annulus $r<|k|<2r$ for every sufficiently small $r>0$. Fewer than $675$ scalar linear readings cannot guarantee recovery, even under deterministic adaptation.
\end{theorem}

\begin{proof}
We first give a dimension count independent of the arithmetic check in the appendix. The zero-position test gives $5\cdot15=75$ dimensions for two velocities. Having eliminated these, the term with two positions and one velocity has $15\cdot5-35=40$, subtracting the symmetric three-tensors. The derivative-free term has dimension $35$.

For $C_p(A,Y,X)$ with two position slots followed by a spatial derivative, the unreduced dimension is $3\cdot15\cdot5=225$. The kernel found above consists of $3\cdot35$ fully symmetric coefficients and $3\cdot15$ divergence coefficients $(Xp)\cdot B(A,Y)$. Their intersection is zero. Otherwise symmetry would give $X B(A,Y)=A B(X,Y)$ for all $X,A,Y$. For $X\in T_n$ multiplication on the left by $n^\top$ gives $B(X,Y)=0$. The spaces $T_n$ span $E$, already by the three coordinate normals. This leaves $75$ dimensions.

For one position, a spatial derivative and a velocity, the dimension before relations is $3\cdot5^3=375$. Subtract $3\cdot25$ terms $(Yp)\cdot D(A,X)$ and $3(5\binom52-\binom53)=120$ coefficients alternating in the last two slots with zero cyclic sum. The cyclic sum maps onto the three-forms. The intersection is again zero. Indeed substituting such a divergence term into the identity $T=0$ of the one-velocity calculation and taking $Y\in T_p$ gives $(Xp)\cdot D(Y,A)=0$ for all $X$, hence $D=0$ by spanning. This leaves $180$.

For two spatial derivatives the integrated test, for each fixed output component, ranges over all symmetric bilinear forms with quadratic coefficients in $p$, restricted to $T_p\times T_p$. The unrestricted dimension is $6\cdot15=90$. By Lemma~\ref{lem:jetlift} the vanishing subspace is parametrized by $45$ coefficients of $C_p$ linear in $p$. Its redundancy is exactly the three constant skew matrices $C_p(Y)=M Yp$. Indeed for zero form the proof of the lemma gives a unique skew matrix on each chart. They agree and have degree zero with no denominators. This gives $5(90-45+3)=240$ dimensions at order zero, with $30$ further dimensions from \eqref{eq:alternating}. The block separation by Cauchy data and dilations above adds these counts, giving $675$ and the asserted successive ranks.

To restrict the inputs, localize the opposite frequencies in the two allowed balls. The integrated identities on TT inputs then extend from the open ball to every nonzero $p$ by clearing the denominators of the input projections and using polynomial identity. The same argument applies to the first-order symbol \eqref{eq:omega}, since the opposite-momentum cross product already vanishes. In that symbol one uses $p$ in place of $n$ before the harmless rescaling to a unit normal. For the last coefficient one may rotate the packet of Proposition~\ref{prop:fourth} and place its peaks at any pair of opposite points in the balls. These arguments use real packets and their polarizations. Polarized tests are in the span of the original real quadratic readings. We can therefore choose a basis from actual real readings, extending the basis one harmonic degree at a time.

Finally take any real harmonic $h$ of degree $j+2$ in Lemma~\ref{lem:mask}. For a Schwartz force $F$ and its moment $h_j[F]$ defined by \eqref{eq:taylor}--\eqref{eq:division} with $B=F$, we have
\begin{equation}\label{eq:projectedmeasurement}
 \alpha\,\ii^j r^{-j}\int\chi_r(k)\, D(n):\Pi_n\wh F(k)\,\dd k
                      =\av{h\,h_j[F]}+O(r^2).
\end{equation}
Indeed the pairing with $M$ annihilates all Taylor orders below $j+2$, while $h nn^\top$ extracts the order $j$ coefficient and has opposite parity to order $j+1$. This yields the stated formula, real by Fourier symmetry. Up to fixed nonzero factors these are the tests used above. In any fixed action basis the resulting square matrix $A_r$ converges to an invertible $A_0$ with error $O(r^2)$ entrywise. Thus the exact finite-$r$ readings determine the action. Along a transcript of fewer scalar linear readings, a nonzero action in the common kernel preserves all answers and hence all subsequent deterministic choices.
\end{proof}

If the readings on the left of \eqref{eq:projectedmeasurement} after normalization have error vector $e_r$ and $\|A_r-A_0\|\le s_{\min}(A_0)/2$, inversion with the known $A_r$ has error at most $2\|e_r\|/s_{\min}(A_0)$ in Euclidean coefficient norm. If the projected Fourier data themselves have uniform error $\epsilon$, the error in a row of order $j$ is bounded by $\alpha\|D\|_\infty\|\chi\|_1\epsilon r^{-j}$. Using $A_0$ instead of $A_r$ for bounded coefficients adds a bias of order $r^2$. For that procedure $r$ of order $\epsilon^{1/4}$ gives error $O(\sqrt\epsilon)$ at fixed design. This is an upper bound, with no claim of optimal conditioning as the input ball shrinks.

\subsection{One sphere of nonzero transfers}\label{sec:sphere}

There is an important distinction between comparing a force with an unknown conserved stress and measuring that force directly. In the second problem the angular dependence of a first derivative can be used. A scalar point reading in spatial Fourier space will mean the real or imaginary part of $E:\wh F(rn)$ with $E$ a real unit TT polarization perpendicular to $n$. The observation time is fixed and $F$ is evaluated on freely chosen Cauchy data. Each such reading depends only on $\Pi_n\wh F(rn)$.

\begin{theorem}[Single-radius recovery]\label{thm:radius}
Let $B$ be the open input ball of Theorem~\ref{thm:finite}. Fix \emph{any} $0<r<\diam B$ and any nonempty open patch of directions. With the same input restriction, $675$ real point readings on this patch at radius $r$ suffice and are necessary for arbitrary cubic recovery. For sufficiently small $r$ one can use a fixed design of $645$ real parts and $30$ imaginary parts. Its inverse error amplification is $O(r^{-1})$. This order cannot be improved for a fixed number of readings on uniformly bounded packets in this band.
\end{theorem}

\begin{proof}
Suppose all the point readings vanish. Polarization in the Cauchy data and complexification give the polarized symbols on inputs at $p\in B$, $q=rn-p\in-B$, with receiver at $-rn$. Indeed localize two independent smooth input bumps about the indicated points and divide by their nonzero scalar convolution. Reality of the original data is no restriction after complexification since the allowed band is symmetric. For each $n$ the open intersection $B\cap(rn+B)$ is nonempty by the strict diameter bound.

Insert the TT projections on arbitrary input and receiver matrices and clear their polynomial denominators. After the free equation removes accelerations, the resulting polynomial in $p,n$ vanishes on an open subset of $\R^3\times\mathbb S^2$. Real analyticity on this connected manifold gives the identity on the entire sphere for arbitrary $p$. Return to the projected symbols with all three momenta nonzero. This step is a uniqueness argument only. The following uses no extrapolation of noisy measurements.

The two-velocity symbol is homogeneous of spatial degree zero under simultaneous scaling of all momenta. It consequently vanishes at every radius, eliminating $Q\dot Q\dot Q$ by the integrated test in Section~\ref{sec:classification}. With one velocity the symbol has degree at most one in a common scale $t$, since the three projections are unchanged for $t\ne0$. For arbitrary inputs at $p,q$ with $k=p+q\ne0$ there are two roots $t=\pm r/|k|$. This eliminates the mixed terms by the one-velocity argument of that section.

The remaining force is the variation of a purely spatial cubic. Its pairing with a TT receiver is symmetric among the three legs at $p,q,-k$ by polarization of the action. At a common scale it is polynomial of degree at most two. In addition to the two roots above it vanishes at $\pm r/|p|$ and $\pm r/|q|$ by permutation. For generic triples there are at least three distinct roots. Continuity gives vanishing for all triples with nonzero momenta. The polarized action therefore vanishes. Thus the real point readings separate the quotient, and a basis of $675$ readings exists by finite dimensionality. The lower bound is that of Theorem~\ref{thm:finite}.

For the small-radius design take the real part at zero along each ray, and the first radial derivative of the imaginary part at zero. Their angular coefficients are polynomial on the sphere for a fixed packet after applying $\Pi_n$, so vanishing on the patch gives vanishing on the sphere. The first group has rank $645$ since a constant matrix killed by every $\Pi_n$ is scalar. Vanishing of the second group as well implies the order-one harmonic condition by \eqref{eq:projectedmeasurement}. The only possible ambiguity is therefore $V$.

In fact $V$ is visible in the first radial derivative. In \eqref{eq:variation} the first term has two external derivatives. For opposite input momenta $p,-p$ with matrices $X,Y\in T_p$, the linear term of the second in direction $n$ is, up to sign,
\[
            p\big([X,Y]n\big)^\top+\big([X,Y]n\big)p^\top .
\]
This follows by differentiating the outer momentum factor once. For $p=e_3$, $n=e_1$, $X=\diag(1,-1,0)$ and $Y=e_1e_2^\top+e_2e_1^\top$, it is nonzero and TT. Rotation and scaling place $p$ anywhere in $B$. The symbol test is valid on packets by the same localization argument, since the undifferentiated symbol at zero vanishes identically. Hence the two groups together have full rank. Choose a basis extending the first group.

Fourier reality makes the real part even and the imaginary part odd along a line. The matrix with real rows unchanged and imaginary rows divided by $r$ therefore tends to the chosen invertible matrix with error $O(r^2)$. This proves the stated inverse bound. For sharpness, fix any norm on the quotient and use a unit multiple of $V$. On packets with uniformly bounded $L^2$ Cauchy data in the given bounded band, \eqref{eq:variation} and Cauchy--Schwarz on the convolutions bound every reading of this action by $C r$ for small $r$. Thus no uniform inverse on a fixed number of such readings can have smaller asymptotic order.
\end{proof}

For the limiting design, using the zero-radius matrix instead of the true normalized matrix gives error $O(r^2+\epsilon/r)$ on bounded action sets when each unscaled reading has error at most $\epsilon$. The choice $r\asymp\epsilon^{1/3}$ gives $O(\epsilon^{2/3})$. The improvement over the harmonic averages uses additional angular information. In particular it does not reduce the localization threshold for the unknown stress in Theorem~\ref{thm:main}.

\section{The sharp spatial cost of a failed moment}\label{sec:cost}

Theorem~\ref{thm:criterion} gives the optimal order of growth of an absolute moment. We now give the exact leading coefficient for a quadratic norm. The distinction matters since the scalar completion \eqref{eq:scalar} need not minimize that norm. All fields in this section have already been tested in time, or are considered on a slice on which \eqref{eq:W} holds.

Fix $j\ge0$, $p=j+2$ and use $h=h_j$, $D,M_p,M_{p+2},a,\alpha,w$ from Lemma~\ref{lem:mask}. Assume $h\ne0$. Put
\begin{align}
 t_*&=\frac{4}{(2p+1)^2},\qquad
 \lambda=1+\alpha-\frac{2(1-t_*)a}{2p+3},\qquad
 c_p=-\frac{2^j\Gamma(p+1/2)}{\pi^{3/2}},\label{eq:lambda}\\
 G_*&=\frac{c_p}{\lambda}
       \left(M_p-\frac{2}{2p+1}M_{p+2}\right),\qquad
 U_*(x)=|x|^{-3-j}G_*(x/|x|),\nonumber\\
 E_R(Y)&=\int_{1<|x|<R}|x|^{3+2j}|Y(x)|^2\,\dd x,\qquad
 \mathcal C_j(h)=\frac{4\pi c_p^2}{\lambda}\av{h^2}.\label{eq:cost}
\end{align}
The field $U_*$ is used only on the exterior of the unit ball.

\begin{theorem}[Optimal coefficient and rigidity of the tail]\label{thm:sharp}
Suppose $W$ solves \eqref{eq:W}, is a measure of polynomial growth in total variation, and is locally square integrable outside the unit ball. Then
\begin{equation}\label{eq:lower}
                \liminf_{R\to\infty} E_R(W)/\log R\ \ge\ \mathcal C_j(h).
\end{equation}
On every sequence $R\to\infty$ for which $E_R(W)=O(\log R)$,
\begin{equation}\label{eq:rigidity}
        \frac{E_R(W)}{\log R}
         =\mathcal C_j(h)+\frac{E_R(W-U_*)}{\log R}+o(1).
\end{equation}
If $h_l=0$ for $0\le l<j$, equality in \eqref{eq:lower} is attained with $W=U_*+O(|x|^{-4-j})$ at infinity and $E_R(W)=\mathcal C_j(h)\log R+O(1)$. These conclusions also hold for $S=W+A$ with Schwartz $A$.
\end{theorem}

For $h(n)=T:n^{\otimes p}$ one has $\av{h^2}=p!|T|^2/(2p+1)!!$ by spherical averaging. In fact the even spherical moment of order $2p$ is the sum over pairings divided by $(2p+1)!!$, as follows by integrating $(n\cdot u)^{2p}$ and polarizing. Only pairings between the two copies of $T$ remain. The coefficients at the two orders used for the directional obstruction and the last cubic coefficient are therefore
\[
             \mathcal C_0=\frac{9}{34\pi}|T|^2,\qquad
             \mathcal C_2=\frac{9450}{229\pi}|T|^2 .
\]
In particular, for fixed data in Proposition~\ref{prop:fourth} the best quadratic cost at order two is proportional to $(b-2)^2$.

\subsection{Two angular components}

Set
\[
 N=M_p+t_*M_{p+2},\qquad
 \beta=\alpha+(1-t_*)aw,\qquad L=(N+\beta D)/\lambda .
\]
Directly from \eqref{eq:C}, $\Pi_n C=w\Pi_n D$ and $n^\top C n=(2/(2p+3)+w)h$. Thus
\begin{equation}\label{eq:L}
         \Pi_nL=0,\qquad n^\top L n=h,\qquad
         \av{|M_p|^2+t_*|M_{p+2}|^2}=\lambda\av{h^2}.
\end{equation}
For the third identity pair $\lambda L$ with $M$, average, and use the orthogonality of distinct harmonic degrees, including that of $D$ to $M$. The coefficient $\lambda$ is positive by \eqref{eq:lambda}.

For a spherical harmonic $Y_l$ of degree $l=p,p+2$, with the convention \eqref{eq:taylor}, the inverse Fourier transform off the origin is
\begin{equation}\label{eq:homogeneous}
 \cF^{-1}\big[(-\ii)^j |k|^jY_l(n)\big](x)
       =c_l |x|^{-3-j}Y_l(\widehat x),\quad
 c_l=\frac{\ii^{l-j}2^j\Gamma((l+3+j)/2)}
                  {\pi^{3/2}\Gamma((l-j)/2)} .
\end{equation}
In particular $c_{p+2}=-(2p+1)c_p/2$. These are classical homogeneous Fourier multipliers \cite{Lemoine}. To check the normalization, write $Y_l=P_l(k)/|k|^l$ with $P_l$ harmonic, and represent $|k|^{j-l}$ as
\[
       \frac1{\Gamma((l-j)/2)}
          \int_0^\infty u^{(l-j)/2-1}e^{-u|k|^2}\,\dd u .
\]
Applying $P_l(-\ii\nabla)$ to the inverse Gaussian $(4\pi u)^{-3/2}e^{-|x|^2/(4u)}$ multiplies it by $(\ii/(2u))^l P_l(x)$, since every trace vanishes. Substituting $|x|^2/(4u)$ gives \eqref{eq:homogeneous}. The input is locally integrable. On the output side the extension at zero is obtained by angular integration first, since Taylor terms of order below $l$ pair to zero. No extra point distribution occurs. The transform has angular degree $l$ by the Gaussian calculation, while a point term of that homogeneity would have derivative order $j<l$. This also proves the dual formula by Fourier inversion.

\subsection{Lower bound and stability}

Let $K_r,Z_L$ be as in \eqref{eq:kernel}--\eqref{eq:bounds}. Integrating over all radii gives
\begin{align}
 \int_0^\infty K_r(x)\frac{\dd r}{r}
 &=|x|^j\,Y_*(\widehat x),\qquad
 Y_*=\frac{M_p-2M_{p+2}/(2p+1)}{4\pi c_p},\label{eq:dual}\\
 L_0&=\int_{\mathbb S^2}|Y_*|^2\,\dd\Omega
        =\frac{\lambda\av{h^2}}{4\pi c_p^2},\nonumber
\end{align}
where $\dd\Omega$ is ordinary area measure. Indeed the radial integral of $r^{-j}\chi_r(k)$ against $\dd r/r$ is $|k|^{-3-j}/(4\pi)$. Angular cancellation at zero justifies the identity in tempered distributions, and \eqref{eq:homogeneous} in the dual direction gives \eqref{eq:dual}. The last equality uses \eqref{eq:L}.

For $1<|x|<L$ the two omitted ends of the integral give
\[
  Z_L(x)=|x|^j\big[Y_*(\widehat x)+O((|x|/L)^2+|x|^{-N})\big],
\]
where constants may depend on $r_*,N$. This follows from the order-$j+2$ zero and rapid decay of $K_1$. For $L<|x|$ use \eqref{eq:bounds}. In particular the squared norm of $Z_L$ on $|x|>1$ with weight $|x|^{-3-2j}$ is $L_0\log L+O(1)$. The unit ball contributes only a bounded amount to the original pairing. Taking $L=R^\gamma$ as in \eqref{eq:bounds}, Cauchy--Schwarz gives
\begin{equation}\label{eq:CS}
 \av{h^2}\log L+O(1)
 \le O(1)+\big(L_0\log L+O(1)\big)^{1/2}\, E_R(W)^{1/2}.
\end{equation}
Divide and then take $\gamma\uparrow1$ to obtain \eqref{eq:lower}. More generally, if the projected or longitudinal data have errors at finite transfer, the left side can be replaced by
\[
 \av{h^2}\log(Lr_*)-
      \int_{1/L}^{r_*}|I_r-\av{h^2}|\,\frac{\dd r}{r}.
\]
The unit-ball and exterior estimates on the right remain necessary. In particular, an error with vanishing mean absolute value on these logarithmic intervals does not change the lower bound.

For \eqref{eq:rigidity} restrict to a sequence with bounded normalized cost. In the pairing on $1<|x|<R$, replacing $Z_L$ by $|x|^jY_*$ costs at most
\[
 E_R(W)^{1/2}
  \left[O(1)+\big(L_0(1-\gamma)\log R\big)^{1/2}\right]
\]
by the preceding estimates, splitting at $L$. Divide by $\log R$ and let $\gamma\uparrow1$. The pairing with $|x|^jY_*$ divided by $\log R$ tends to $\av{h^2}$. Since $G_*=(4\pi c_p^2/\lambda)Y_*$ and $E_R(U_*)=\mathcal C_j(h)\log R$, expansion of the square gives \eqref{eq:rigidity}. For a fixed stress, every sequence of radii attaining the lower coefficient thus gives the same angular profile in this logarithmic mean.

\subsection{Attainment}

Let $\theta$ be smooth, radial, compactly supported and equal to one near zero. Use the polynomials in \eqref{eq:division} and put
\begin{align}
 \wh W(k)&=\theta(k)
 \left[\sum_{l=0}^j(-\ii)^l P_l(k)I+(-\ii)^j|k|^j L(n)\right]\nonumber\\
 &\quad +I\, n^\top\left[\wh B(k)-\theta(k)\sum_{l=0}^j(-\ii)^l B_l(k)\right]n .
 \label{eq:attain}
\end{align}
With all lower obstructions zero, \eqref{eq:L} gives both identities \eqref{eq:W} at every nonzero momentum. The second line is of order $j+1$ at zero in the dyadic estimate of Section~\ref{sec:moment}. The $D$ part of $|k|^j L$ is polynomial. Removing $\theta$ from the other homogeneous terms changes the inverse by a rapidly decreasing function at large $|x|$, since sufficiently many derivatives of the high-frequency remainder are integrable. Formula \eqref{eq:homogeneous} now gives precisely $U_*+O(|x|^{-4-j})$. The cross term with this remainder is integrable in the weighted norm calculation. This proves attainment. If the lower obstructions vanish throughout a smooth history the construction is linear in the data and \eqref{eq:primitive} restores the current. Adding $A$ changes none of the limiting assertions by the triangle inequality. This completes the proof of Theorem~\ref{thm:sharp}.

The sharp constant here refers to the square norm, with the freedom to use \eqref{eq:primitive}. We have proved the sharp \emph{growth order} for absolute moments, without optimizing their numerical coefficient. The multipliers in \eqref{eq:scalar} are second Riesz transforms up to sign. General results on cancellations and decay for such transforms include \cite{Ward}. The freedom to minimize over tensors with two prescribed projections is specific to the present problem.

\section{The derivative bound and a metric comparison}\label{sec:geometry}

\subsection{What higher derivatives can change}

\begin{corollary}[The low orders survive higher derivatives]\label{cor:higher}
Allow any finite number of derivatives in the constant-coefficient cubic, still testing all free packets. If \eqref{eq:budget} holds at order two then the part with at most two derivatives agrees with $L_*$ on the action quotient. Already at three derivatives there are additional nonzero cubic actions passing every spatial moment test.
\end{corollary}
\begin{proof}
Split the action into homogeneous derivative degrees $r$ and dilate the free history to $Q(\lambda t,\lambda x)$. Test at time zero, which entails no loss by time translation. For $Y$ homogeneous harmonic of degree $j+2$ the force integral in \eqref{eq:measurement} for degree $r$ scales as $\lambda^{r-j-3}$, including all substitutions of the free equation. The energy term scales with $r=2$. Comparing separate powers for all $\lambda>0$ and using Theorems~\ref{thm:criterion} and \ref{thm:main} proves the first assertion.

For the second take the anisotropic density
\[
           L'=(\partial_1Q_{23}-\partial_2 Q_{13})^3 .
\]
Its variation under $Q\mapsto Q+\nabla^2\phi$ vanishes pointwise for every smooth $\phi$. Thus its symmetric Euler derivative $F'$ has zero double divergence. Add $F'/g$ to the stress and use \eqref{eq:primitive}. This works to every spatial order. The action is nonzero on TT fields. At frequencies $e_1,e_1,-2e_1$ take in every slot the polarization $e_2e_3^\top+e_3e_2^\top$. The product of the three curl factors is nonzero. Projecting small bumps as in Section~\ref{sec:representative} and using a common compact time cutoff gives a nonzero complex polarization, hence a nonzero real action.
\end{proof}

One can even preserve proper rotations at three derivatives by taking $\tr[(\operatorname{curl} Q)^3]$, with curl acting on each column. It again kills Hessians in the varied slot. For a real nonzero momentum the Fourier curl maps the TT plane to itself and its square is $|p|^2 I$ there, as seen in a transverse orthonormal frame. Prescribe its three outputs to be the matrices $X,Y,Z$ of Section~\ref{sec:representative} at their respective momenta. Their trace product is $-2$, so the action is nonzero by the same localization. This interaction breaks reflection symmetry.

These examples use the allowed freedom in the current. A strictly instantaneous example at higher order is $\tr[(\mathcal D Q)^3]$, where $(\mathcal D Q)_{ij}=\epsilon_{iab}\epsilon_{jcd}\partial_a\partial_c Q_{bd}$. Its Euler derivative is a double curl, already divergence-free. On TT inputs $\mathcal D Q=-\Delta Q$. For the momenta and matrices of Section~\ref{sec:representative}, $\tr(XYZ)=-2$, so the same localization argument gives a nonzero cubic. Thus even demanding differential improvements cannot identify an unrestricted derivative expansion.

\subsection{Comparison with the tensor action of gravity}

The following comparison is made after the selection and uses extra geometric structure. Put $h=2gQ$, $\gamma=\exp h$, and choose unit lapse and zero shift. Then $\det\gamma=1$. Up to cubic order the spatial integral of
\begin{equation}\label{eq:geo}
       \frac{1}{2g^2}\left[R(\gamma)
             +\tfrac14\tr\big((\gamma^{-1}\dot\gamma)^2\big)\right]
\end{equation}
equals that of $L_2+L_*$. Here the curvature convention is
$R=\gamma^{ij}(\partial_k\Gamma^k_{ij}-\Gamma^k_{il}\Gamma^l_{jk})$
when the determinant is one.

For a direct check, $\Gamma^k_{ik}=0$, and integrating the derivative of the Christoffel symbol by parts gives twice the quadratic connection term by metric compatibility. Expanding the remaining product yields
\[
 \int R=\tfrac14\int(2J_2-J_1),\qquad
 \begin{aligned}
 J_1&=\gamma^{ij}\gamma^{kl}\gamma^{mn}
        \partial_i\gamma_{km}\partial_j\gamma_{ln},\\
 J_2&=\gamma^{ij}\gamma^{kl}\gamma^{mn}
        \partial_i\gamma_{km}\partial_l\gamma_{jn}.
 \end{aligned}
\]
For the algebraic contraction one can set $\gamma=I$ at a point by linear coordinates. Four times the product then sums $(\partial_i\gamma_{kl})^2-(\partial_l\gamma_{ki}-\partial_k\gamma_{li})^2$. Through cubic order $J_1=|\nabla h|^2-U[h]$. Indeed the commutator in $\gamma^{-1}\partial_i\gamma=\partial_i h+[\partial_i h,h]/2+\cdots$ has zero trace against a symmetric matrix. This also leaves $|\dot h|^2$ in the kinetic trace. In $\int J_2$ the quadratic term and each term differentiating $h^2/2$ vanish by transversality and integration by parts. The three inverse metrics contribute $-I_1,-I_1,-\int V[h]$, with
\[
 I_1=\int h_{ij}\partial_i h_{km}\partial_k h_{jm}
      =-\int(\partial_k h_{ij})(\partial_i h_{km})h_{jm}=-\int V[h].
\]
Hence $\int J_2=\int V[h]$ to this order. Substitution proves \eqref{eq:geo} with the stated normalization.

This calculation can also be compared at the level of the full ambiguity in \eqref{eq:family}. In \cite[Eqs.~(12) and (60)]{BCG} use their $\kappa'=1$ and denote their parameter by $\sigma_B$. Restrict their metric to $g^{00}=-1$, $g^{0i}=0$ and $g_{ij}=\gamma_{ij}$. Suppress the overall constant. The first contraction is
\[
         2\sigma_B\gamma_{bj}\partial_k\gamma^{bc}\partial_c\gamma^{jk}.
\]
Its integral contributes $2\sigma_B\int V[h]$ through cubic order. The quadratic term and the terms with a derivative on $h^2$ integrate to zero, leaving $h_{bj}\partial_k h_{bc}\partial_c h_{jk}$. The second contraction is the kinetic trace minus $J_1$. Thus $b=2\sigma_B$ on this path. Their internal gauge-symmetry test and the present spatial moment test give the same distinguished coefficient. Likewise the spatial tensor term in \cite[Eq.~(15)]{Gao} satisfies
\[
 \int (h_{ik}h_{jl}-\tfrac12 h_{ij}h_{kl})\partial_k\partial_l h_{ij}
              =\int\big(V[h]+\tfrac12 U[h]\big)
\]
by two integrations by parts in the first product and one in the second. These equalities concern restricted actions. Restricting the metric before varying omits the scalar and vector constraint equations. No conclusion on those equations follows from the cubic calculation alone.

\section{Ten scalar tests for the linear metric operator}\label{sec:metric}

Supplying a conserved source leaves a separate question about the operator to which it couples. Here we \emph{add} a spacetime metric perturbation, linear gauge symmetry and an off-shell divergence identity. We extend \cite[Vol.~14, P591]{RD} by dropping spatial symmetry and testing only one diagonal polarization at each of ten covectors. In the quadratic-action framework, the ten dual coefficients at mass dimension four and their decomposition into nine vacuum combinations and an isotropic Newton coefficient already appear in \cite[Eqs.~(33)--(35) and the subsequent discussion]{KMshort}. We obtain the coefficient space directly for operators, without assuming an action, and give a minimal set of exact linear measurements.

Use $x^0=t$ and $\eta=\diag(-1,1,1,1)$. Let $L$ be a real constant-coefficient linear operator of order at most two, from covariant symmetric tensors to contravariant symmetric tensors. Use the formal symbol $\partial_\mu\mapsto q_\mu$, with no factor of $\ii$. Assume for all $q,v,h$ that
\begin{equation}\label{eq:metricidentities}
 L(q)[qv^\top+vq^\top]=0,\qquad q^\top L(q)[h]=0 .
\end{equation}
For $q=(z,kn)$, $k>0$, take any orthonormal $U,V$ in $n^\perp\subset\R^3$, and put $u=(0,U)$, $v=(0,V)$, $X=uu^\top-vv^\top$. Read the single scalar
\[
                R_L(z,k,n)=X:L(q)[X].
\]

\begin{theorem}[A minimal set of symbol evaluations]\label{thm:metric}
The operators satisfying \eqref{eq:metricidentities} form a ten-dimensional space and are automatically formally self-adjoint. The nine tests
\[
 R_L(1,1,n)=0,\qquad
 n\in\{\pm e_i:1\le i\le3\}\cup
       \{(e_i+e_j)/\sqrt2:1\le i<j\le3\}
\]
force $L$ to be a scalar multiple of the linearized Einstein operator with both indices raised. The additional static test $R_L(0,1,e_3)=-1$ fixes that multiple to one. These ten readings determine an arbitrary operator in the class. Fewer scalar linear readings cannot do so, even with deterministic adaptation.
\end{theorem}

\begin{proof}
For arbitrary four-component columns set $F(q,u,v)=u^\top L(q)[vv^\top]u$. The identities allow adding multiples of $q$ to $u$ or $v$. Conversely for $t\ne0$,
\[
 F(q+tu,u,v)=t^{-2}F(q+tu,q,v).
\]
The left side is polynomial in $t$ and the right side is bounded at infinity. Thus one can add multiples of $u$ to $q$, and likewise of $v$ to $q$. These elementary shears generate $\mathrm{SL}_3(\R)$ acting on the three columns.

Write $w=*(q\wedge u\wedge v)$ using the ordinary Euclidean coordinate identification in this algebraic step. Independent triples with the same $w$ are bases of the same three-plane related by a determinant-one matrix. A dependent triple can be changed to have a zero second column. Hence $F=f(w)$ with $f(0)=0$. Reversing $u$ shows $f$ is even. On any two-plane choose $u,v$ orthonormal in its complement. As $q$ ranges over the plane, $w$ is an invertible linear function of $q$ there. Thus $f$ restricts to a quadratic form on every two-plane. It follows that $f(w)=w^\top H w$ for a symmetric $H$. Indeed the parallelogram identity holds on each pair, giving additivity of the polarization by the usual polarization identity, and real homogeneity follows on the plane of the pair.

Conversely each symmetric $H$ gives such an $L$ by separately polarizing in $u,v$. Invariance under adding $q$ gives \eqref{eq:metricidentities}. The symbol is quadratic in $q$ and symmetric under interchange of the two tensor slots, proving formal self-adjointness. Every $w$ occurs, proving the dimension count. For the designated transverse pair, $w=\pm(k,-zn)$, and repeated-column terms vanish. Hence
\[
                 R_L(z,k,n)=-2 f(k,-zn).
\]
The axial tests force $H_{0i}=0$, $H_{ii}=-H_{00}$, and the bisectors give $H_{ij}=0$ for distinct spatial indices. The static test gives $H_{00}=1/2$.

To verify the normalization, write $q^2=\eta^{\alpha\beta}q_\alpha q_\beta$ and $h_*=\eta^{\alpha\beta}h_{\alpha\beta}$. Before raising the output indices, the linearized Einstein symbol is
\begin{align*}
 2G^{(1)}_{\mu\nu}(q)[h]
 &=q_\mu q^\alpha h_{\alpha\nu}+q_\nu q^\alpha h_{\alpha\mu}
      -q^2h_{\mu\nu}-q_\mu q_\nu h_*\\
 &\quad-\eta_{\mu\nu}(q^\alpha q^\beta h_{\alpha\beta}-q^2h_*).
\end{align*}
It obeys both identities and sends $X$ to $(z^2-k^2)X/2$, giving the stated readings since $X:X=2$. The same ten tests on differences have trivial kernel. Finally, along any transcript with fewer than ten scalar linear queries there is a nonzero operator in their common kernel. Adding it preserves all answers and therefore every subsequent query.
\end{proof}

These are readings of an operator on specified inputs. Wave arrival times alone do not supply the static normalization or establish the assumed gauge identities.

\begin{corollary}[Error of the ten readings]\label{cor:metric}
If each of the ten measurements has absolute error at most $\epsilon$, the largest entrywise error of the recovered $H$ is at most $(1+\sqrt2)\epsilon/2$. The factor is sharp for these directions.
\end{corollary}
\begin{proof}
Write $r_0$ for the static reading, $r_i^\pm$ for the two axial readings and $r_{ij}$ for the bisectors. Solving $R_L=-2f(k,-zn)$ gives
\begin{align*}
 H_{00}&=-r_0/2,\qquad H_{0i}=(r_i^+-r_i^-)/8,\qquad
 H_{ii}=-H_{00}-(r_i^++r_i^-)/4,\\
 H_{ij}&=-r_{ij}/2+
 \tfrac18\sum_{a=i,j}\big[(1+\sqrt2)r_a^++(1-\sqrt2)r_a^-\big]\quad (i<j).
\end{align*}
The largest absolute row sum occurs in the last line. The signs of the coefficients there realize the bound, since any list of ten errors is the image of a change of $H$.
\end{proof}

The final datum here is a static diagonal TT evaluation. In \cite{KMshort} the additional combination is an isotropic Newton coefficient. The two procedures need not involve the same physical measurement.

\section{Discussion}\label{sec:discussion}

There are three distinct inferences. The integrated force detects whether the energy of a directed wave can be missing from the shear source. The next two spatial moments distinguish the form of a cubic interaction. The linear metric operator can be recovered from scalar symbol evaluations if the additional identities in Section~\ref{sec:metric} are supplied. None of these steps identifies a microscopic clock or establishes a universal stress normalization for matter.

The most restrictive physical input of the cubic result is the comparison at small \emph{spatial} transfer for every free history with the energy in \eqref{eq:energy}. Measuring only the projection on the radiative shell, averaging over directions, or knowing only total energy does not supply these data. Already a pair of oppositely moving Fourier components can probe the spatial moments without exciting a freely propagating receiver at the same frequency. The tests include both position and velocity data. This is why time-derivative coefficients can be constrained although the final cubic is spatial.

The construction in \cite[Vol.~14, P562--P564]{RD} motivates the missing-force question by comparing energy and drive in the same preparation. Its modified dynamics and subsequent metric completion in P582--P593 require further hypotheses. Here the free wave and the order of the interaction have been taken as inputs. The results give a criterion for such a comparison, without a microscopic derivation of the modified dynamics. Earlier scalar and clock tests in \cite[Vol.~9, \S\S AB.11 and AC.16]{RD} address different measurements of the total wave charge.

The count of $675$ refers to scalar outputs with freely chosen data. The number of packets or detector sites needed to produce such outputs depends on the apparatus. Open problems include choosing well-conditioned packets for a given noise model, identifying which stress improvements can arise from a microscopic time-local dynamics, and determining the effect of positivity conditions on the joint energy and flux. The optimal square-norm tail and \eqref{eq:stableb} give quantitative information under fixed calibrations. They leave the experimental conditioning of the full inverse problem open.

\paragraph{Reproducibility.}
The standalone program \texttt{RD12\_Checks\_v1.py} uses NumPy and SymPy. It verifies the finite ranks in Appendix~\ref{sec:ranks}, the angular identities for the sharp costs, polarized conservation and variation formulas, and the ten-reading inversion. The analytical proof of Theorem~\ref{thm:main} is independent of these computations.

\appendix

\section{A finite rank certificate for the cubic tests}\label{sec:ranks}

Here we describe an independent finite calculation of the cubic dimensions in Theorem~\ref{thm:finite}. The row sets and sampling points are given explicitly. The program supplied with the paper implements these operations. In particular, no singular-value tolerance enters the result.

\subsection{Reduction to finite columns}

Subtract $L_*$ and write $F_\Delta$ for the Euler derivative of the difference. By Theorem~\ref{thm:criterion} the homogeneous tests are
\begin{equation}\label{eq:null}
   \int (\kappa\cdot x)^j\,\kappa^\top F_\Delta(x)\kappa\,\dd x=0,
       \qquad \kappa^\top\kappa=0,\quad \kappa\in\C^3 .
\end{equation}
The transpose is bilinear. Indeed $(\kappa\cdot x)^{j+2}$ is harmonic, and its Hessian supplies the test up to a nonzero factor. Conversely, a polynomial vanishing on this complex cone is divisible by $k^\top k$. Divide in $k_3$ and evaluate the linear remainder at the two distinct roots for generic $k_1,k_2$. Thus all harmonic tests of the same order are included. For the finite lower bounds we only use the necessary direction.

Integrate second derivatives by parts. Write
\[
 q=(Q_{11},Q_{22},Q_{12},Q_{13},Q_{23}),\quad
 v=\dot q,\qquad d_{ia}=\partial_i q_a .
\]
Use $Q_{33}=-q_1-q_2$ and remove three entries by
\begin{equation}\label{eq:eliminate}
 d_{11}=-d_{23}-d_{34},\quad d_{22}=-d_{13}-d_{35},\quad
 d_{14}=-d_{25}+d_{31}+d_{32}.
\end{equation}
The six monomial types in Table~\ref{tab:ranks} use these $5+5+12$ formal variables, with repeated factors in a block indexed by nondecreasing coordinate lists.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Type & Columns & Divergences & Order 0 & Through 1 & Through 2\\
\midrule
$q^3$   &35 &0 &35&35&35\\
$q^2d$ &180 &105 &75&75&75\\
$q^2v$ &75 &35 &40&40&40\\
$qd^2$ &390 &120 &240&269&270\\
$qdv$ &300 &120 &180&180&180\\
$qv^2$ &75 &0 &75&75&75\\
\midrule
Total &1055 &380 &645&674&675\\
\bottomrule
\end{tabular}
\caption{Ranks for arbitrary constant coefficients. The last three columns are cumulative ranks of the tests on each block after separating the velocity degrees.}\label{tab:ranks}
\end{table}

For the divergence rows take the coefficient vectors of
\begin{equation}\label{eq:parts}
 \partial_\mu(q_aq_bq_c),\qquad
 \partial_\mu(q_aq_b\partial_\nu q_c)-
 \partial_\nu(q_aq_b\partial_\mu q_c).
\end{equation}
Use each allowed derivative direction, or pair $\mu<\nu$, with time last. Use $a\le b\le c$ for the first and $a\le b$ with arbitrary $c$ for the second. Expand before \eqref{eq:eliminate}, canceling the mixed second derivatives. These are genuine null actions. More generally, every zero integrated TT action passes \eqref{eq:null}. Its first variation against arbitrary TT fields vanishes, so the projected force is zero away from zero transfer. Theorem~\ref{thm:criterion} applied with zero comparison stress and zero energy proves the assertion. Hence the test rank and the dimension of the zero actions sum to at most the number of columns.

\subsection{Constructing the test rows}

For a vector $l$ define $u=e_3\times l$, $w=l\times u$, and the two polynomial TT matrices
\begin{equation}\label{eq:pol}
      X_1(l)=(l^\top l)uu^\top-ww^\top,\qquad
      X_2(l)=uw^\top+wu^\top .
\end{equation}
Their TT identities are polynomial even at complex arguments. Let $r,s,z$ range independently from $0$ to $4$ and use
\[
 p=(1,r,s)^\top,\quad
 \kappa=(1-z^2,\ii(1+z^2),2z)^\top,\quad
 q'=-p-\lambda\kappa .
\]
For each of the four pairs $\alpha,\beta\in\{1,2\}$ make three legs, listing spatial frequency, matrix and formal time frequency in that order, as follows
\begin{equation}\label{eq:legs}
 (\lambda\kappa,\kappa\kappa^\top,-t-u),\qquad
 (p,X_\alpha(p),t),\qquad (q',X_\beta(q'),u).
\end{equation}
Here $t,u$ are auxiliary scalars. On each leg $(l,X,\omega)$ use the five coordinates of $X$ for the positions, $l_i$ times those coordinates for the retained spatial derivatives and $\omega$ times them for the velocities. For a column with three factors, sum the products over all six assignments of legs to factors. Repeated factors still count with multiplicity. A common power of $\ii$ from differentiation is suppressed in each block.

We justify these rows using the equations on free data. First, at a fixed time polarize in the two Cauchy data. The coefficient with two velocities tests only $qv^2$. It is the mixed coefficient of $tu$ in \eqref{eq:legs}, obtained by evaluation at $(1,1)$ minus the two unit-axis evaluations. Indeed integration by parts in the varied slot gives frequency $-t-u$ by the product rule. Terms involving acceleration act on positions by the wave equation and have no mixed velocity coefficient. The full rank in the last row of Table~\ref{tab:ranks} eliminates this block first. Next one position and one velocity test $q^2v,qdv$ by setting $t=1,u=0$. The position tests use the other three blocks. At order zero dilating the two hard frequencies separates the distinct spatial derivative counts within each group. Equivalently, use rescaled Cauchy data and compare powers of the scaling parameter. After the order-zero tests only $qd^2$ needs higher tests.

For clarity, $\lambda$ denotes a Taylor parameter at zero, not a physical complex transfer. With a real receiver momentum $l$ and a constant receiver matrix $Z$, the spatial integral paired with $e^{\ii l\cdot x}Z$ is the convolution of the polarized symbol with input profiles at $p$ and $-p-l$. Take $Z=\kappa\kappa^\top$ and the formal derivatives $(\kappa\cdot\nabla_l)^j$ at zero. These yield \eqref{eq:null} times $\ii^j$. The TT coordinates of the receiver and their derivatives along $l=\lambda\kappa$ satisfy every relation used in \eqref{eq:eliminate}. Thus the same jets result if the Euler derivative is computed using reduced coordinates.

Use arbitrary smooth scalar Fourier bumps multiplying \eqref{eq:pol} on the inputs and complexify by polarization. At order zero their products localize at any chosen nonzero $p$ and give pointwise vanishing of the symbol. At each next order the terms differentiating a scalar bump multiply lower symbol coefficients already zero for every $p$. The remaining coefficient must again vanish pointwise. This proves the necessity of the rows at the stated frequencies. The argument takes formal derivatives of smooth profiles only at real momenta.

\subsection{Exact arithmetic and two intermediate ranks}

Reduce Gaussian integers modulo $65537$ by $\ii\mapsto256$, since $256^2=-1$ in this field. A nonzero minor after reduction is a nonzero minor before reduction. The following specifies the elimination in Table~\ref{tab:ranks} independently of any polynomial manipulation library.

\begin{enumerate}
\item For each block stack the expanded rows \eqref{eq:parts} and compute their rank. For each test block stack the $5^3\cdot4=500$ rows from \eqref{eq:legs} at $\lambda=0$, using the velocity rule above.
\item For $qd^2$ also make the matrices $A_l$ at $\lambda=l$, $1\le l\le6$. Each entry has degree at most six, since only $X_\beta(q')$ depends on $\lambda$ among the input matrices and has degree at most four. With $V_{lm}=l^m$ for $0\le l,m\le6$, append first $\sum_l(V^{-1})_{1l} A_l$ and then $\sum_l(V^{-1})_{2l} A_l$ to the stack starting with $A_0$.
\item To compute each rank start with zero pivots. Scan columns from left to right. If a nonzero entry occurs below the pivot rows, move the first such row to the next pivot position, divide it by its entry and subtract its multiples to clear the column below. Count the pivots. All entries are reduced modulo $65537$.
\end{enumerate}

For each block the divergence rank plus the last test rank equals the number of columns. The bounds are therefore exact over characteristic zero and exhaust all action relations. At the smaller orders these computations give lower bounds on test ranks. The $30$ independent classes in \eqref{eq:alternating} and the surviving density $V$ in Section~\ref{sec:classification} give the matching upper bounds. In particular one need not infer an upper bound on a characteristic-zero rank from a single reduction.

\subsection{An independent single-radius check}

The program also checks a rational grid for Theorem~\ref{thm:radius}. In \eqref{eq:legs} replace the three spatial momenta by $k,p,q'$ with
\[
 k=\frac{(2i,2j,1-i^2-j^2)^\top}{1+i^2+j^2},\qquad
 p=(x,y,20+z)^\top,\qquad q'=-p-k ,
\]
where $i,j,x=1,\ldots,4$, $y=0,\ldots,3$ and $z=0,1$. Choose both polarizations \eqref{eq:pol} independently on each of the three legs. Thus $|k|=1$ and the input momenta are in opposite balls of radius seven about $\pm20e_3$. Use the same time-frequency rules and now concatenate all blocks of a given velocity type. Suppressed powers of $\ii$ merely rescale columns. For zero, one and two velocities respectively the ranks are $380,220,75$ modulo $65537$. These saturate the analytical dimensions. This grid tests polarized Fourier symbols. The existence proof for actual smooth packets is given in Section~\ref{sec:sphere}.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup
\end{document}